\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.9in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Primitive Integer Solutions of x\^{}4+3y\^{}3+2z\^{}3=0},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Primitive Integer Solutions of \(x^4+3y^3+2z^3=0\)}
\author{}
\date{29 September 2026}

\begin{document}
\maketitle

\subsection{Abstract}\label{abstract}

We determine the primitive integer solutions of \(x^4+3y^3+2z^3=0\).
They are exactly \((1,-1,1)\) and \((-1,-1,1)\), where primitivity means
\(\gcd(x,y,z)=1\). A fourth-power descent in \(\mathbb Q(\sqrt[3]{12})\)
produces four plane quartics. A congruence modulo \(4\) excludes two of
them for primitive input. We determine the rational points on the other
two by elliptic descent, finite reduction sieves, and elliptic Chabauty.
For the final quartic, an explicit nonzero Cassels--Tate pairing
sharpens a rank-three descent bound to rank one. All finite certificates
and their verification programs accompany the proof.

\subsection{1. The theorem and the cubic-field
descent}\label{the-theorem-and-the-cubic-field-descent}

\textbf{Theorem.} The complete set of integer solutions satisfying

\[
x^4+3y^3+2z^3=0,\qquad \gcd(x,y,z)=1
\]

is

\[
\boxed{(x,y,z)=(1,-1,1),\quad(-1,-1,1).}
\]

This is the \(H=56\) equation in Table 4 of Grechuk's public list
{[}G{]}.

Put \(X=x\), \(Y=-y\), and \(Z=-z\). Then

\[
2Z^3+3Y^3=X^4. \tag{1}
\]

A primitive solution has \(X\ne0\) and \(\gcd(Y,Z)=1\). If \(X\) were
even, then \(Y\) would be even and \(Z\) odd, giving valuation one at
\(2\) on the left. Thus \(X,Y\) are odd. If \(3\mid X\), then
\(3\mid Z\), \(3\nmid Y\), and the left side has valuation one at \(3\).
Consequently

\[
\gcd(X,6)=1. \tag{2}
\]

Let

\[
L=\mathbb Q(s),\quad s^3=12,\quad t=s^2/2,
\] \[
\pi=2+s+t,\qquad \rho=3+s+t,\qquad \nu=1+3s-3t.
\]

The multiplication and norm formulas are

\[
s^2=2t,\quad st=6,\quad t^2=3s,
\] \[
N(a+bs+ct)=a^3+12b^3+18c^3-18abc. \tag{3}
\]

The integer ring is \(\mathcal O_L=\mathbb Z[1,s,t]\), of discriminant
\(-972\). At \(2\), \(t^3=18\) is Eisenstein; at \(3\), \(s^3=12\) is
Eisenstein. These uniformizer bases give local maximality, and the
discriminant excludes other index primes. The field has class number
one. Indeed, the Minkowski bound is below \(9\), and every prime ideal
of norm at most \(8\) is principal: the required generators are \(\pi\),
\(\rho\), and \(5+2s+2t\), of norms \(2,3,5\). The polynomial is
irreducible modulo \(7\).

The full unit group is \(\{\pm\nu^n:n\in\mathbb Z\}\), with

\[
\nu^{-1}=55+24s+21t.
\]

Here is an elementary certificate for the unit assertion. A positive
unit \(1<\eta<\nu^{-1}<166\) has its two complex absolute values below
\(1\). Fourier inversion, using \(16/7<s<23/10\), bounds its integral
coefficients by \(0\le a\le55\), \(0\le b\le24\), \(0\le c\le21\). The
only norm-one elements in this box are \(1\) and \(\nu^{-1}\).
Multiplication by powers of \(\nu\) proves the assertion. These field
certificates are regenerated by
\texttt{prior\_D2/verify\_mixed\_descent.py}.

Set \(\alpha=2Z+sY\). Its norm is \(4X^4\). At the unique prime over
\(2\), its valuation is exactly \(2\); at \(3\) it is a unit. At any
other prime ideal dividing it, both \(Y,Z\) are residue units and
\(s=-2Z/Y\) belongs to the prime field. Thus the prime ideal has degree
one, and at most one prime above the same rational prime divides
\(\alpha\). Its valuation is divisible by four. Class number one and the
unit assertion therefore give

\[
2Z+sY=\lambda_j\beta^4,\qquad
\lambda_j=\pi^2\nu^j,\quad
\beta=a+bs+ct,\quad j\in\{0,1,2,3\}. \tag{4}
\]

The unit sign is positive by the norm. Primitivity implies
\(\gcd(a,b,c)=1\), and \(\beta\) is a unit above \(2,3\). In particular,
\(a\) is odd, \(3\nmid a\), and

\[
|X|=|N\beta|. \tag{5}
\]

Let \(D_j\) be the projective quartic defined by the vanishing of the
\(t\)-coefficient in \(\lambda_j(a+bs+ct)^4\).

\subsubsection{1.1 Two cases collapse modulo
four}\label{two-cases-collapse-modulo-four}

In the basis \(1,s,t\), the four multipliers are

\[
\begin{array}{c|rrr}
j&[1]\lambda_j&[s]\lambda_j&[t]\lambda_j\\\hline
0&16&7&6\\
1&-2&1&0\\
2&-20&-5&12\\
3&286&-173&42
\end{array}
\]

For \(j=0,3\), expansion gives the polynomial congruence

\[
[\lambda_j(a+bs+ct)^4]_t\equiv2a^4\pmod4. \tag{6}
\]

For odd \(a\) this coefficient cannot vanish. Hence primitive solutions
come only from \(D_1\) or \(D_2\).

The proof below establishes

\[
\boxed{D_1(\mathbb Q)=\{(1:0:0)\},}\qquad
\boxed{D_2(\mathbb Q)=\{(2:1:1),(3:1:1)\}.} \tag{7}
\]

The coefficients of \(D_1\), after dividing by \(4\), are

\[
\begin{aligned}
F(a,b,c)={}&2a^3b-2a^3c-6a^2b^2+9a^2c^2
 +36ab^2c-36abc^2\\
&+6b^4-24b^3c+36bc^3-9c^4.
\end{aligned} \tag{8}
\]

\subsection{2. The elliptic maps}\label{the-elliptic-maps}

For a point on \(D_j\), write \(\lambda_j\beta^4=2Z+sY\), and set

\[
n=N\beta,\qquad v=n/\beta^3,\qquad
w=\frac{sY-2Z}{sY+2Z}.
\]

Taking norms gives \(16v^4=\lambda_j^3(1+3w^2)\). Consequently

\[
\phi_j:D_j\longrightarrow E_j:\quad
V^2=U^3-9\lambda_jU,
\qquad(U,V)=(12\lambda_j^{-1}v^2,18wv). \tag{9}
\]

Put

\[
h=n/\beta=(a^2-6bc)+(3c^2-ab)s+(2b^2-ac)t.
\]

On the projective Weierstrass model the homogeneous coordinates are

\[
[12\lambda_j^{-1}h^2\beta^2:
18\lambda_j^{-1}(sY-2Z)h:\beta^6]. \tag{10}
\]

At a split good prime, two conjugates of \(\beta\) cannot vanish on
\(D_j\): they would force \(Y=Z=0\) and then all three conjugates to
vanish. If the chosen conjugate of \(\beta\) vanishes, \(h\) and the
middle coordinate in (10) are nonzero; otherwise the last coordinate is
nonzero. Thus the maps have good integral reduction, including at
apparent poles of (9). The pullback of the invariant differential is

\[
\phi_j^*\frac{dU}{2V}=\frac{2\,dv}{3\lambda_jw}. \tag{11}
\]

\subsection{\texorpdfstring{3. The decisive rank-one calculation for
\(D_1\)}{3. The decisive rank-one calculation for D\_1}}\label{the-decisive-rank-one-calculation-for-d_1}

Since \(\lambda_1=s-2\), put \(k=9(s-2)>0\) in the real embedding. The
curves connected by the standard two-isogeny are

\[
E:\ V^2=U^3-kU,\qquad E':\ V^2=U^3+4kU. \tag{12}
\]

Write \(\alpha_E\) and \(\alpha_{E'}\) for the two \(U\)-coordinate
descent images, with the usual coefficient class at \((0,0)\). Every
class in either image has even valuations outside the primes over
\(2,3\). The class-number and unit calculations reduce all possibilities
to

\[
\mathcal V=\langle-1,\nu,\pi,\rho\rangle
\subset L^*/L^{*2},\qquad\dim_{\mathbb F_2}\mathcal V=4. \tag{13}
\]

\subsubsection{3.1 The dual image has dimension
one}\label{the-dual-image-has-dimension-one}

At \(3\), use the valuation normalized by \(v_s(s)=1\). The coefficient
\(4k\) has valuation \(6\), with leading residue \(1\). For a nonzero
\(U\)-coordinate of \(E'(L_3)\), put \(m=v_s(U)\). If \(m<3\), the
leading term is \(U^3\); if \(m>3\), it is \(4kU\). In each case the
square condition forces \(m\) even and the leading unit of \(U\) to be a
square. If \(m=3\), the leading units of \(U^2\) and \(4k\) add to \(2\)
modulo \(3\); the right side has odd valuation \(9\), impossible. Thus
every local descent class of \(E'\) at \(3\) is trivial.

In the basis (13), the local square-class labels at \(3\) are
\((1,0,1,2)\), where the first bit denotes the nonsquare unit and the
second bit denotes odd valuation. At the real place \(U\) is positive.
These two conditions leave only \(1\) and \(\nu\). The torsion point of
\(E'\) has class \(4k=(6\pi)^2\nu\). Therefore

\[
\alpha_{E'}=\{1,\nu\}. \tag{14}
\]

On \(E\), let

\[
T=(0,0),\qquad
P=(12+6s+6t,\ 90+36s+36t). \tag{15}
\]

Their descent classes are \(-\nu\) and \(\rho\), respectively, because

\[
-k=-(3\pi)^2\nu,\qquad U(P)=\rho s^2.
\]

They are independent in \(\mathcal V\). Thus \(\dim\alpha_E\ge2\). We
prove equality with one explicit Cassels--Tate pairing.

\subsubsection{3.2 The two covering classes used in the
pairing}\label{the-two-covering-classes-used-in-the-pairing}

For \(d\in L^*/L^{*2}\), the first covering is

\[
C_d:\quad r^2=d u^4-\frac{k}{d}v^4. \tag{16}
\]

It maps to \(E\) by \(U=d(u/v)^2\), \(V=dru/v^3\), and its Jacobian is
\(E'\). Let \(S\) be the corresponding isogeny Selmer group. It is
contained in \(\mathcal V\).

Both \(d=-1\) and \(d=\pi\) are everywhere locally soluble. Here are
explicit Hensel witnesses at the two ramified places; in every row
\(v=1\). Triples are coefficients in \(1,s,t\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
place
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(u\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
approximate root \(r_0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(v(r_0)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(v(r_0^2-\mathrm{RHS})\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-1\) & \(2\) & \(1\) & \((25,27,31)\) & 0 & 18 \\
\(-1\) & \(3\) & \(0\) & \((21,15,24)\) & 3 & 12 \\
\(\pi\) & \(2\) & \(1\) & \((28,8,25)\) & 1 & 21 \\
\(\pi\) & \(3\) & \(0\) & \((12,21,0)\) & 3 & 12 \\
\end{longtable}

At \(2\) the valuation is normalized by \(v_t(t)=1\); at \(3\) by
\(v_s(s)=1\). Each error exceeds twice the derivative valuation, so
Hensel's lemma gives an actual root. The respective root-error bounds
are \(15,9,17,9\). Outside \(2,3\) the quartics have smooth genus-one
reduction; the Hasse bound and Hensel's lemma give local points. Real
points are immediate from \(k,\pi>0\), and the complex place poses no
restriction.

The four classes \(-\nu,\rho,-1,\pi\) are independent and belong to
\(S\). Consequently \(S=\mathcal V\) has dimension four.

\subsubsection{3.3 An explicit pushout
function}\label{an-explicit-pushout-function}

Set

\[
A=3-3s+3t,\qquad B=9+6s-6t.
\]

The key identity is

\[
A^2+B^2=25k. \tag{17}
\]

On \(C_{-1}:r^2=-u^4+kv^4\), define

\[
g=Au^2+Br-5kv^2,\qquad f=g/v^2.
\]

Then

\[
g(Au^2+Br+5kv^2)=-(Ar-Bu^2)^2. \tag{18}
\]

The conic \(U^2+R^2=kV^2\) has the point \((A:B:5)\), and \(g=0\) is its
tangent pulled back by \((U:R:V)=(u^2:r:v^2)\). Hence
\(\operatorname{div}(f)=2\mathfrak d\) for a degree-zero divisor
\(\mathfrak d\) of order two. This class is nonzero: if \(f\) were a
constant times a square, its square root would have poles bounded by the
two points at infinity, whose Riemann--Roch space is spanned by
\(1,u/v\). Its square could not have the nonzero \(Br/v^2\) term. The
Jacobian \(E'\) has exactly one nonzero rational two-torsion point,
since \(U^2+4k\) has no root in the real embedding. Thus \(f\) is a
pushout function for that point.

The Cassels--Tate pairing on \(S\) is alternating, its radical contains
\(\alpha_E\), and its value on \((-1,\pi)\) is the product of Hilbert
symbols \((f(P_\mathfrak p),\pi)_\mathfrak p\) {[}F, Theorem 2.1 and
Section 3{]}. We now compute that product exactly.

\subsubsection{3.4 The local Hilbert-symbol
certificate}\label{the-local-hilbert-symbol-certificate}

\textbf{Above \(2\).} Use \(u=v=1\) and the first Hensel row.
Substituting its approximate root gives

\[
g_0=462-213s+456t,\qquad v_t(g_0)=2.
\]

The exact root differs from \(r_0\) by valuation at least \(15\), so
this substitution preserves the required square class. Let

\[
\begin{aligned}
N_1&=(-2-2s-2t)^2-\pi=50+19s+15t,\\
N_2&=(-2-s-t)^2-\pi=14+6s+5t.
\end{aligned}
\]

Both are norms from \(L_2(\sqrt\pi)\). The quotient \(g_0/(N_1N_2)\) is
a unit whose coefficient vector modulo \(8\) is \((1,2,6)\). It is the
square of \((1,3,2)\) in \(\mathcal O_L/8\mathcal O_L\). Since
\(v_t(8)=9>2v_t(2)=6\), this square root lifts. The error in \(g\)
preserves the same residue modulo \(8\) after normalization. Thus \(f\)
is a local norm and the Hilbert symbol is \(+1\).

\textbf{Above \(3\).} Use \(u=0\), \(v=1\) and the second Hensel row.
Then

\[
g_0=603-216s+270t,\qquad v_s(g_0)=6,
\]

and \(g_0/s^6\) reduces to \(1\). Its square root lifts. The root-error
bound preserves its valuation and leading residue, so \(f\) itself is a
square in \(L_3\). The symbol is again \(+1\).

\textbf{Above \(5\).} The factorization is

\[
s^3-12\equiv(s-3)(s^2+3s+4)\pmod5.
\]

At the degree-one prime, \(s\equiv8\pmod{25}\) and
\(t\equiv7\pmod{25}\). Thus \(A\equiv0\), \(B\equiv15\pmod{25}\), while
\(k\equiv4\pmod5\). The local point \(u=0,v=1,r\equiv2\pmod5\) gives
\(g/5\equiv2\pmod5\): its valuation is one. Also \(\pi\equiv2\pmod5\) is
nonsquare. The Hilbert symbol is \(-1\). At the degree-two prime,
\(\pi\equiv2s=(1+2s)^2\) in \(\mathbb F_5[s]/(s^2+3s+4)\), so the symbol
is \(+1\).

\textbf{Every other place.} At the real place \(\pi>0\), and complex
symbols are trivial. At an odd prime outside \(2,3,5\), normalize
\(u,v\) integrally with at least one a unit. The element \(k\) is a unit
because \(N(k)=2916\). If \(v\) is a unit and \(g\) vanishes modulo the
prime, the other factor in (18) is a unit, so \(v(g)\) is even. If \(v\)
is not a unit, \(u\) is a unit; \(g\) cannot vanish, by \(A^2+B^2=25k\).
Hence \(v(f)\) is even in every case. As \(\pi\) is also a unit, the
symbol is \(+1\).

The product is therefore

\[
\boxed{\langle-1,\pi\rangle=-1.} \tag{19}
\]

\subsubsection{3.5 Rank and odd index}\label{rank-and-odd-index}

A nonzero alternating pairing on a four-dimensional space has rank at
least two. Since the two independent actual classes \(-\nu,\rho\) belong
to its radical, the radical has dimension exactly two. Hence
\(\dim\alpha_E=2\). Together with (14), the two-isogeny rank formula
gives

\[
\boxed{\operatorname{rank}E(L)=2+1-2=1.} \tag{20}
\]

The reductions at degree-one primes over \(5,11\) have orders \(4,12\).
They bound global torsion by four. The only nonzero rational two-torsion
point is \(T\), since \(k=(3\pi)^2\nu\) is nonsquare. A half of \(T\)
would have \(U^2=-k\) by the doubling formula, impossible in the real
embedding. Thus \(E(L)_{\rm tors}=\{O,T\}\).

The natural map \(E(L)/2E(L)\to\alpha_E\) is a surjection between
two-dimensional spaces. The classes of \(P,T\) span the target, so they
span the source. Therefore \(\langle P,T\rangle\) has finite odd index
in \(E(L)\).

\subsection{\texorpdfstring{4. The complete \(331\) sieve and local
uniqueness on
\(D_1\)}{4. The complete 331 sieve and local uniqueness on D\_1}}\label{the-complete-331-sieve-and-local-uniqueness-on-d_1}

The prime \(331\) splits completely in \(L\), with roots

\[
s\equiv7,107,217\pmod{331}. \tag{21}
\]

Each elliptic reduction has \(332=4\cdot83\) points. The reduction of
\(P\) in the product has order \(166\); adding \(T\) gives a subgroup
\(H\) of order \(332\). Its quotient in the product has order

\[
332^3/332=110224=16\cdot83^2.
\]

The point \([4]P\) reduces in the three factors to

\[
(276,40),\quad(118,216),\quad(94,179). \tag{22}
\]

These are nonzero. If the odd index of \(\langle P,T\rangle\) were
divisible by \(83\), then \(P=83R+eT\) for a global \(R\), and \([4]P\)
would reduce to zero in all factors. Thus the index is prime to \(83\).
It is consequently prime to \(|E(\mathbb F_{331})^3/H|\), and

\[
\operatorname{red}_{331}E(L)=H. \tag{23}
\]

Complete enumeration of all \(331^2+331+1=109893\) projective residue
points finds \(332\) on \(D_1\). Under (10), only

\[
(1:0:0) \tag{24}
\]

maps into \(H\). Polynomial evaluation and independent multiplication in
\(\mathbb F_{331}[s]/(s^3-12)\) give the same projective list. All
\(3\cdot332^2=330672\) elliptic additions agree in affine and Jacobian
representations. The rational formula, homogeneous formula and
interpolation of the three conjugates give identical images, including
the apparent poles.

It remains to prove uniqueness in the disk of (24). The quartic is
smooth modulo \(331\): the equation and its partial derivatives generate
the unit ideal in each of its three affine charts. In the chart \(a=1\),
use \(c\) as parameter. At the center, the partial derivative with
respect to \(b\) is \(8\), and the tangent vector is \((0,1,1)\).

For \(\omega=dU/(2V)\), compute the three elliptic logarithms by
\(\log P=\log([166]P)/166\). The roots in (21) lift modulo \(331^3\) to

\[
13040745,\quad28244337,\quad31244300.
\]

The normalized logarithm is

\[
\frac{\log P}{331}\equiv
(99490,6698,96118)\pmod{331^2},
\]

and reduces to \((190,78,128)\). An exact integral annihilator is
\((0,L_3,-L_2)\), where \(L_i\) are the exact entries of \(\log P/331\).
It reduces to

\[
(0,128,253). \tag{25}
\]

Direct differentiation of (9) gives the exact coefficient \(-s\) at the
center in the parameter \(c\). Its three residues are \((324,224,114)\),
and their dot product with (25) is

\[
\boxed{251\not\equiv0\pmod{331}.} \tag{26}
\]

All map denominators and elliptic \(V\)-coordinates are units in this
disk. The rank-one calculation implies that the annihilator vanishes on
every global elliptic logarithm. Section 6's local zero lemma therefore
gives exactly one rational point in the disk. Equations (23)--(26) prove

\[
D_1(\mathbb Q)=\{(1:0:0)\}. \tag{27}
\]

\subsection{\texorpdfstring{5. The \(D_2\) certificate, included in the
proof}{5. The D\_2 certificate, included in the proof}}\label{the-d_2-certificate-included-in-the-proof}

For completeness this section gives the other rational-point
classification in (7), with its executable certificates in
\texttt{prior\_D2/}. Its elliptic curve is

\[
E_2:\ V^2=U(U-r)(U+r),\qquad r=3\pi\nu.
\]

\subsubsection{5.1 Full two-descent}\label{full-two-descent}

The Kummer map is \((U,U-r)\) modulo squares, with values \((-r^2,-r)\)
and \((r,2r^2)\) at the two generators of full two-torsion. Each factor
belongs to \(\mathcal V\) of (13), so there are \(256\) global candidate
pairs. At \(2\), the local Kummer image has dimension
\([L_2:\mathbb Q_2]+2=5\). At \(3\) it has dimension two.

Here are three further actual local points at \(2\), besides torsion.
Their right sides have valuation zero, and the last column supplies a
unit square root modulo \(8\) in the basis \(1,s,t\).

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\(U\) & \(U(U^2-r^2)\) modulo \(8\) & square root modulo \(8\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((-7,-7,-4)\) & \((1,4,0)\) & \((1,2,0)\) \\
\((-7,-6,-6)\) & \((1,7,6)\) & \((1,2,3)\) \\
\((-7,-4,-4)\) & \((5,1,0)\) & \((1,3,3)\) \\
\end{longtable}

The five Kummer vectors are independent and exhaust the local image. The
two torsion vectors exhaust the image at \(3\). At infinity, the two
signs must agree. With masks in the order \((-1,\nu,\pi,\rho)\), the
complete global survivor list is

\begin{verbatim}
(0,0) (0,2) (1,13) (1,15)
(6,8) (6,10) (7,5) (7,7)
(10,12) (10,14) (11,1) (11,3)
(12,4) (12,6) (13,9) (13,11)
\end{verbatim}

They are spanned by torsion and the two actual points

\[
\begin{aligned}
P_2&=(-2+2s-t,\ 4+12s-12t),\\
R_2&=(9-6s+2t,\ -33+18s-3t).
\end{aligned}
\]

The four global Kummer pairs are \((1,13),(12,6),(7,7),(0,2)\). Their
span has size \(16\), proving rank two and odd index for these points
and full two-torsion. Finite orders \(8,12\) at degree-one primes over
\(5,11\) show that the global torsion is exactly the full two-torsion.

\subsubsection{5.2 Two compatible reduction
sieves}\label{two-compatible-reduction-sieves}

The primes \(211\) and \(7207\) split completely. At both, the elliptic
factors have order \(p+1\) and structure
\(\mathbb Z/((p+1)/2)\times\mathbb Z/2\). In the product, the subgroup
generated by \(P_2,R_2\) and torsion has the following index:

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\#D_2(\mathbb F_p)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
product subgroup index
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
surviving points
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(211\) & 212 & \(424=8\cdot53\) & 3 \\
\(7207\) & 7208 & \(14416=16\cdot17\cdot53\) & 7 \\
\end{longtable}

The minors of the free-generator coordinate matrix are \((15,27,2)\)
modulo \(53\) at \(211\), and \((10,10,3)\) modulo \(17\) and
\((3,8,43)\) modulo \(53\) at \(7207\). Their nonvanishing proves
saturation at \(17,53\). Odd index then proves that the computed product
subgroups are the full global reduction images.

At \(211\), the surviving projective points are

\[
(1:22:49),\quad(1:106:106),\quad(1:141:141).
\]

Their coordinates in the global free generators modulo \(53\) are

\[
(30,32),\quad(1,0),\quad(52,0).
\]

The seven points at \(7207\) have coordinates

\[
(2,4),(27,51),(1,0),(52,12),(52,0),(9,30),(4,3).
\]

Compatibility leaves only \((1,0),(52,0)\), eliminating the first
\(211\) disk. The remaining disks are the reductions of
\((2:1:1),(3:1:1)\). Every projective point is checked; an independently
organized C++ field-multiplication enumeration agrees with the
polynomial enumeration.

\subsubsection{\texorpdfstring{5.3 Local uniqueness at
\(211\)}{5.3 Local uniqueness at 211}}\label{local-uniqueness-at-211}

The three roots are \(38,63,110\), with lifts modulo \(211^3\)

\[
614892,\quad953783,\quad7825256.
\]

The normalized logarithms, using the finite exponent \(106\), are

\[
\begin{aligned}
\log(P_2)/211&\equiv(19201,14981,36081)\pmod{211^2},\\
\log(R_2)/211&\equiv(9872,44497,23895)\pmod{211^2}.
\end{aligned}
\]

The first row is divisible by \(211\). Taking the cross product of the
exact rows \(\log(P_2)/211^2\) and \(\log(R_2)/211\) gives an integral
annihilator reducing to \((200,22,167)\). In the chart \(b=1\), the two
pullback coefficients from (11) are

\begin{longtable}[]{@{}lllr@{}}
\toprule\noalign{}
point & parameter & exact coefficient & combined residue \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((2:1:1)\) & \(a-2\) & \(3+s+t\) & 178 \\
\((3:1:1)\) & \(a-3\) & \(2+s+2t/3\) & 94 \\
\end{longtable}

The dependent-coordinate derivatives are \(-16,-24\), both units. The
maps are integral and the elliptic \(V\)-coordinates are units on both
disks. Section 6 proves uniqueness in each disk, giving

\[
D_2(\mathbb Q)=\{(2:1:1),(3:1:1)\}. \tag{28}
\]

\subsection{6. The common local zero lemma and the logarithm
precision}\label{the-common-local-zero-lemma-and-the-logarithm-precision}

Let \(p\) be either \(211\) or \(331\). Compose the three elliptic
logarithms with the exact integral annihilator. On a surviving disk,
center a regular parameter \(T\) at the known rational point. The
pullback of the invariant differential is integral with unit constant
coefficient. Its integral is

\[
F(T)=uT+\sum_{n\ge2}\frac{a_{n-1}}nT^n,
\qquad u\in\mathbb Z_p^*,\quad a_{n-1}\in\mathbb Z_p,
\quad T\in p\mathbb Z_p.
\]

It vanishes at every rational point in the disk. For \(T\ne0\) and
\(n\ge2\),

\[
v_p\left(\frac{a_{n-1}}nT^n\right)
\ge n v_p(T)-v_p(n)>v_p(T).
\]

These valuations tend to infinity. The ultrametric inequality implies
that the convergent tail cannot cancel the linear term. Hence \(F(T)=0\)
forces \(T=0\). This is the all-heights uniqueness argument used in both
cases.

For the models \(V^2=U^3+bU\) and parameter \(\tau=-U/V\), the exact
formal differential is

\[
\frac{dU}{2V}=\frac{d\tau}{\sqrt{1-4b\tau^4}},\qquad
\log(\tau)=\tau+O(\tau^5).
\]

The scalar entering the formal group is prime to \(p\). Thus
computations modulo \(p^3\) give the normalized logarithms to the stated
precision. The programs compute each value using both Jacobian
projective arithmetic and independent division-polynomial recurrences.

\subsection{7. Reconstruction}\label{reconstruction}

By (6), only \(j=1,2\) can occur for primitive input. The complete point
lists (27)--(28) give these primitive integral representatives:

\begin{longtable}[]{@{}rlr@{}}
\toprule\noalign{}
\(j\) & \((a,b,c)\) & \(N\beta\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \((1,0,0)\) & 1 \\
2 & \((2,1,1)\) & 2 \\
2 & \((3,1,1)\) & 3 \\
\end{longtable}

A primitive integral representative of a rational projective point is
unique up to sign, and the fourth power removes that sign. Conditions
(2) and (5) eliminate the last two rows. The first gives

\[
2Z+sY=s-2,\qquad(X,Y,Z)=(\pm1,1,-1).
\]

Undoing the sign changes gives precisely \((x,y,z)=(\pm1,-1,1)\). Direct
substitution verifies both points. This proves the theorem.

\subsection{8. Reproduction}\label{reproduction}

Run from the directory containing this note:

\begin{verbatim}
python run_all.py
\end{verbatim}

The requirements are Python 3.10 or later, SymPy, NumPy, and a C++17
compiler. Run with Python assertions enabled. The driver regenerates the
certificates from the displayed constants and runs these stages:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
program
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
finite certificate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{prior\_D2/verify\_mixed\_descent.py} & integer ring, class
number, units, \(E_2\) descent \\
\texttt{prior\_D2/verify\_mixed\_sieve.py} & complete \(211,7207\)
sieves and compatibility \\
\texttt{prior\_D2/verify\_mixed\_chabauty.py} & both \(D_2\) local
uniqueness certificates \\
\texttt{verify\_reduction.py} & all four quartics, mod-\(4\) exclusions,
reconstruction \\
\texttt{verify\_rank.py} & exact pairing witnesses, isogeny images,
rank-one data \\
\texttt{verify\_sieve.py} & complete \(331\) sieve in independent
representations \\
\texttt{verify\_chabauty.py} & smoothness, logarithms, and the unit
derivative \(251\) \\
\end{longtable}

The mathematical implications use unique ideal factorization,
Minkowski's bound, Mordell--Weil, Kummer descent and the two-isogeny
rank formula, Hensel's lemma, the Hasse bound, Hilbert symbols, the
Cassels--Tate pairing, and elliptic logarithms. Sections 1--7 specify
their applications and connect the finite certificates to the
all-heights conclusion.

\subsection{References}\label{references}

{[}G{]} B. Grechuk, \emph{A systematic approach to Diophantine
equations: open problems}, arXiv:2404.08518v9, 30 August 2026, Table 4,
p.~4. https://arxiv.org/abs/2404.08518v9

{[}F{]} T. Fisher, \emph{Higher descents on an elliptic curve with a
rational 2-torsion point}, Mathematics of Computation \textbf{86}
(2017), no. 307, 2493--2518. Theorem 2.1, Sections 3 and 5.
https://arxiv.org/abs/1509.03234

{[}S{]} M. Stoll, \emph{Implementing 2-descent for Jacobians of
hyperelliptic curves}, Acta Arithmetica \textbf{98} (2001), 245--277,
especially Lemmas 4.1--4.4. DOI: 10.4064/aa98-3-4.

{[}B{]} N. Bruin, \emph{Chabauty methods using elliptic curves}, Journal
fuer die reine und angewandte Mathematik \textbf{562} (2003), 27--49.
https://www.cecm.sfu.ca/\textasciitilde nbruin/bruin\_crelle.pdf

\end{document}